\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\C}{\mathbb C}

\usepackage{esint,bm,mathrsfs}

\newcommand{\E}{\mathbb E}

\title[Rough singular integrals]{Dimension-Free Variation and Jumps for Rough Singular Integrals}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Dimension-Free Variation and Jumps for Rough Singular Integrals},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For mean-zero $L\log L$ angular kernels with probability surface measure, we prove dimension-independent $L^p$ bounds for homogeneous singular integrals, their maximal radial truncations, $q$-variation and quadratic jumps for $1<p<\infty$ and $q>2$.
\end{abstract}
\maketitle

\section{Introduction}
For odd angular kernels one can pair opposite rays and apply a one-dimensional estimate. For a general mean-zero kernel an antipodal pair need not have zero average. We pair two independent uniform directions instead. The plane they span retains radial distance, so a single decomposition applies to an entire path of truncations.

For a path of truncations the cancellation has to hold at every radius. A bound for a single Fourier multiplier does not control oscillation between its truncations. Our use of a second random direction supplies cancellation inside each plane, with an integrable bound on the planar kernel norm. This lets us keep the angular regularity at $L\log L$.

The fixed-dimensional inputs are the classical theorem of Calder\'on and Zygmund \cite{CZ} and the planar jump bound of Ding, Hong and Liu \cite[Theorem 1.2(ii)]{DHL}, together with the variation bound of Campbell et al.~\cite{CJRW} (see also \cite[Theorem A]{DHL}). Passing a jump bound through the plane average requires the uniform norm equivalence of \cite[Corollary 2.11]{MSZ}. We use surface probability throughout. With unnormalized area measure the operator acquires a factor $|S^{d-1}|$.

\section{Statement and normalizations}

For \(d\ge2\), let \(\sigma_d\) denote probability surface measure on \(S^{d-1}\). Put \(\Phi(u)=u\log(e+u)\) for \(u\ge0\) and use the Luxemburg norm
\[
\|g\|_{\Phi,\mu}=\inf\{a>0:\int \Phi(|g|/a)\,d\mu\le1\}.
\]
Let \(\Omega\in L\log L(\sigma_d)\) be complex or real with \(\int\Omega\,d\sigma_d=0\). For \(0<\epsilon<R<\infty\) define
\[
T^d_{\Omega;\epsilon,R}f(x)
=\int_{S^{d-1}}\Omega(\theta)\int_\epsilon^R f(x-r\theta)\,\frac{dr}{r}\,d\sigma_d(\theta).
\tag{1}
\]
This equals \(|S^{d-1}|^{-1}\int_{\epsilon<|y|<R}\Omega(y/|y|)|y|^{-d}f(x-y)\,dy\). Set \(T^d_{\Omega;\epsilon}=T^d_{\Omega;\epsilon,\infty}\) with the usual tail interpretation. For a scalar path $a=(a_\epsilon)_{\epsilon>0}$ let $\mathcal I_m$ consist of the finite lists $0<s_1<t_1\le\cdots\le s_m<t_m$. Define
\[
 \begin{aligned}
 V^q(a)&=\sup_{m\ge1}\sup_{\mathcal I_m}
 \Big(\sum_{k=1}^m|a_{t_k}-a_{s_k}|^q\Big)^{1/q},\\
 N_\lambda(a)&=\sup\big(\{0\}\cup\{m\ge1:\exists\, (s_k,t_k)_{k=1}^m\in\mathcal I_m,\
  \min_k |a_{t_k}-a_{s_k}|>\lambda\}\big).
 \end{aligned}
\]
Inserting the gaps gives the usual partition definition of variation. Adding a constant to the path leaves both quantities unchanged.

\begin{theorem}
For every \(1<p<\infty\), \(q>2\),
\[
\begin{split}
&\|\sup_{0<\epsilon<R<\infty}|T^d_{\Omega;\epsilon,R} f|\|_p
+\|V^q(T^d_{\Omega;\epsilon} f:\epsilon>0)\|_p
\\ &\quad{}+\sup_{\lambda>0}\|\lambda N_\lambda(T^d_{\Omega;\epsilon} f)^{1/2}\|_p
\le C_{p,q}\|\Omega\|_{\Phi,\sigma_d}\|f\|_p .
\end{split} \tag{2}
\]
The principal value $\lim_{\epsilon\downarrow0}T^d_{\Omega;\epsilon} f$ exists almost everywhere and has $L^p$ norm at most $C_p\|\Omega\|_{\Phi,\sigma_d}\|f\|_p$.
\end{theorem}
\begin{remark}
All constants are independent of $d$. Only the variation estimate depends on $q$. For odd kernels line rotation suffices with an angular $L^1$ norm for maximal truncations and variation. The weak $(1,1)$ problem lies outside the range of the theorem.
\end{remark}
\begin{remark}
A chain of jumps gives a disjoint list. In the reverse direction start at $s_1$. At each pair choose $s_k$ if its value differs from the last selected value by more than $\lambda/2$, and $t_k$ otherwise. The triangle inequality gives one new jump above $\lambda/2$ for each pair. Thus the two conventions give equivalent jump estimates.
\end{remark}

\section{Pairing independent directions in a random plane}

Let \(F=(u,v)\) be Haar probability on ordered orthonormal 2-frames of \(\mathbb R^d\) (for \(d=2\), Haar \(O(2)\)). Write \(\theta_F(\beta)=u\cos\beta+v\sin\beta\). Let \(\beta\) be uniform on \([0,2\pi)\) and let \(\alpha\in[0,\pi]\) be independent with probability density
\[
d\nu_d(\alpha)=c_d(\sin\alpha)^{d-2}\,d\alpha
\]
where \(c_d^{-1}=\int_0^\pi(\sin\alpha)^{d-2}\,d\alpha\). Then
\[
\theta=\theta_F(\beta),\qquad \phi=\theta_F(\beta+\alpha)
\tag{3}
\]
are independent uniform vectors on \(S^{d-1}\). Indeed set $\tilde{u}=\theta_F(\beta)$ and $\tilde{v}=\theta_F(\beta+\pi/2)$. Rotation in the frame plane preserves the Haar law. Thus $\tilde{u}$ is uniform on the sphere and, conditionally on it, $\tilde{v}$ is uniform on its perpendicular unit sphere, including the two equiprobable points for $d=2$. Now
\[
 \phi=\tilde{u}\cos\alpha+\tilde{v}\sin\alpha .
\]
The law $\nu_d$ is exactly the polar angle law about $\tilde{u}$ for a uniform point on the sphere. Thus the conditional law of $\phi$ given $\theta=\tilde{u}$ is $\sigma_d$, proving independence.

With \(\Omega_F(\beta)=\Omega(\theta_F(\beta))\), define its actual circle kernel
\[
K_F(\beta)=\Omega_F(\beta)-\int\Omega_F(\beta-\alpha)\,d\nu_d(\alpha).
\tag{4}
\]
The argument is periodic modulo \(2\pi\). For a.e. frame, \(\Omega_F\in L^\Phi(d\beta/(2\pi))\) by Fubini, and \(K_F\) has mean zero on that circle, because the second term preserves its circle integral. For any finite radial annulus and compact bounded \(f\), (3) gives
\[
\begin{aligned}
T^d_{\Omega;\epsilon,R}f(x)
&=\mathbb E_{F,\beta,\alpha}\left[
\Omega_F(\beta)\int_\epsilon^R
\big(f(x-r\theta_F(\beta))-f(x-r\theta_F(\beta+\alpha))\big)\,\frac{dr}{r}
\right]\\
&=\mathbb E_F S^F_{K_F;\epsilon,R}f(x), \\
S^F_{K;\epsilon,R}f(x)
&=\int_0^{2\pi} K(\beta)\int_\epsilon^R f(x-r\theta_F(\beta))\,\frac{dr}{r}\,\frac{d\beta}{2\pi}.
\end{aligned}\tag{5}
\]
The first equality uses \(\mathbb E\Omega(\theta)=0\) and independent companion \(\phi\), so the second radial term has globally zero contribution. The second equality is the circle change of variable \(\beta\mapsto\beta+\alpha\). All integrals over finite annuli are absolutely convergent for these inputs. The cancellation in (4) gives a mean-zero planar operator on every affine plane parallel to $F$, with the original radial cutoffs.

\section{The averaged Orlicz norm}

Let \(a>\|\Omega\|_{\Phi,\sigma_d}\) with \(\int\Phi(|\Omega|/a)\le1\) (or use a larger value and then decrease). For the circle measure \(\tau=d\beta/(2\pi)\), let \(B_F=\int\Phi(|\Omega_F|/a)\,d\tau\), so \(\mathbb E_F B_F\le1\) by the uniform sphere marginal. Convexity, the triangle inequality, and that convolution in (4) is a probability averager give
\[
\int\Phi(|K_F|/(2a))\,d\tau\le B_F .
\]
For \(B_F\le1\) this bounds the Luxemburg norm by \(2a\). For \(B_F>1\), convexity and \(\Phi(0)=0\) give \(\Phi(z/B_F)\le\Phi(z)/B_F\), so the norm is at most \(2a B_F\). Consequently
\[
\mathbb E_F\|K_F\|_{\Phi,\tau}
\le 2a\,\mathbb E_F\max(1,B_F)
\le2a(1+\mathbb E_F B_F)\le4a.
\tag{6}
\]
Taking the infimum in \(a\) proves the desired bound. Only the average over frames enters the estimate.

\section{Planar estimates and averaging over frames}
For finite time sets $I$ put $J^p_2(a:I)=\sup_{\lambda>0}\|\lambda N_\lambda(a:I)^{1/2}\|_p$. By \cite[Corollary 2.11]{MSZ} it is equivalent to a seminorm $\|\!|a|\!\|_{p,I}$ with comparison constants depending only on $p$. On finite $I$ it is bounded above by a constant depending on $I,p$ times the ordinary path-valued $L^p$ norm.

For a mean-zero planar kernel $K\in L^\Phi(\tau)$ the maximal truncation estimate follows from \cite{CZ}, the $q$-variation bound for $q>2$ from Campbell et al.~\cite{CJRW}, and the jump bound from Ding, Hong and Liu \cite[Theorem 1.2(ii)]{DHL}. All apply for $1<p<\infty$.

To see the linear dependence on $\|K\|_{\Phi,\tau}$, fix $I=\{\epsilon_1<\cdots<\epsilon_m\}$. Subtract the last value, so
\[
 S_{K;\epsilon_k}f-S_{K;\epsilon_m}f=S_{K;\epsilon_k,\epsilon_m}f,\qquad
 \|S_{K;\epsilon_k,\epsilon_m}\|_{p\to p}
 \le\log(\epsilon_m/\epsilon_1)\|K\|_{L^1(\tau)} .
\]
For this fixed list the operator depends continuously and linearly on $K$ in the Banach space of zero-mean $L^\Phi$ kernels, since $\|K\|_1\le\|K\|_\Phi$. The finite-path variation seminorm and the equivalent jump seminorm are continuous for the ordinary path norm. Here are the details of the uniformity in the time list. Let $X$ be the mean-zero kernel space with Luxemburg norm, and let $Y_I$ be the finite path space modulo constant paths equipped with the equivalent jump norm. For each $I$, let $A_I(K)$ send $f$ to the path of differences displayed above, viewed in $Y_I$. The annular estimate makes $K\mapsto A_I(K)$ a continuous linear map from $X$ to $\mathcal L(L^p,Y_I)$ with a bound that may initially depend on $I$. For each fixed $K$, the planar jump theorem and the uniform comparison of norms imply
\[
 \sup_I\|A_I(K)\|_{\mathcal L(L^p,Y_I)}<\infty .
\]
To apply uniform boundedness with a common scalar target, use all functionals $K\mapsto \ell(A_I(K)f)$ with $\|f\|_p\le1$ and $\|\ell\|_{Y_I^*}\le1$. Their pointwise supremum is finite by the preceding display. Since $X$ is Banach, their norms are uniformly bounded. Taking the supremum first in $\ell$ and then in $f$ yields $\sup_I\|A_I(K)\|\le C_p\|K\|_\Phi$. The identical argument with the variation norm gives the constant $C_{p,q}$. For the maximal estimate use finite lists of annuli, each bounded by two tails.

Fix \(F\), disintegrate \(x=z+Fy\) with \(z\in F^\perp,y\in\mathbb R^2\). Thus \(S^F_{K}\) on each slice is the planar operator on \(f(z+F\cdot)\); Lebesgue measure factors orthogonally without any Jacobian, giving the planar maximal and variation bounds on the whole space with the same constants. For a fixed $\lambda>0$ integrate the $p$th powers over slices before taking the supremum. Indeed, writing $f_z(y)=f(z+Fy)$, for a fixed list and threshold the slice inequality gives
\[
 \int_{F^\perp}\|\lambda N_\lambda(S_{K;\cdot} f_z:I)^{1/2}\|_{L^p_y}^p\,dz
 \le C_p^p\|K\|_{\Phi,\tau}^p\int_{F^\perp}\|f_z\|_{L^p_y}^p\,dz .
\]
The right side is independent of $\lambda$ and the last integral equals $\|f\|_p^p$. Taking roots and the supremum gives
\[
 J^p_2(S^F_{K;\cdot} f)\le C_p\|K\|_{\Phi,\tau}\|f\|_p. \tag{7}
\]
Minkowski's inequality applies to the maximum and variation in (5). For jumps we use the equivalent seminorm above. Fix $R>\max I$. The integrand in (5) takes values in the separable space $L^p(\R^d;\C^I)$. Joint measurability implies weak measurability by integration against dual tests and hence strong measurability by Pettis' theorem. The finite-annulus bound and (6) give integrability of its norm. The Bochner average thus exists, and continuity of the seminorm permits approximation by simple functions. Consequently
\[
 J_2^p\big(\E_F S^F_{K_F;\cdot,R} f:I\big)
 \le C_p^2\,\E_F J_2^p(S^F_{K_F;\cdot,R} f:I)
 \le C'_p\|\Omega\|_{\Phi,\sigma_d}\|f\|_p. \tag{8}
\]
The last constant is independent of \(|I|\) by the actual norm equivalence. A common top radial cutoff simply subtracts the same full-tail operator at that cutoff from each path value, so it changes neither variation nor jumps. Maximal over annuli is controlled by two tails in the plane. Thus fixed finite annuli suffice.

\section{Extension and principal values}
For compact smooth \(f\), the full tails exist pointwise; on any compact set of \(x\), taking \(R\) large enough exhausts the entire radial support (this is independent of frames). Pass \(R\to\infty\) and then move through all rational positive times and rational jump thresholds. More generally for \(f\in L^p\), the tails and truncated radial paths are defined a.e. and continuous in positive truncation time. To justify without angular \(L^{p'}\), on any fixed ball of radius \(L\) in \(x\), decompose into transverse \(z\in\theta^\perp\) and longitudinal \(s\). For each \(z\), H\"older on the line bounds
\[
\int_\epsilon^\infty |f(z+(s-r)\theta)|\,dr/r
\le C_p\epsilon^{-1/p}\big(\int_\mathbb R |f(z+u\theta)|^p du\big)^{1/p}.
\]
Integrate \(s\) over the bounded ball slice and \(z\) by H\"older on its bounded projection. The resulting local \(L^1_x\) bound is finite uniformly in \(\theta\) (constant may depend on the fixed dimension and ball, only needed for pointwise definition), so averaging against \(|\Omega|\in L^1(\sigma_d)\) is justified. It also proves local convergence for fixed truncated times of compact smooth approximations in \(L^p\). Absolute radial integrability above each positive rational cutoff gives continuous dependence on positive time a.e.; at infinity the tail tends to zero by dominated convergence, using the integrable majorant above any fixed positive rational cutoff. A subsequence of dense approximations gives pointwise convergence at each rational time. Fatou now passes all finite rational path bounds (strict jump thresholds ensure lower semicontinuity), then monotone exhaustion gives (2). Continuity passes to all times and all thresholds. The finite \(V^q\) guarantees existence of both endpoint limits: infinitely many oscillations of fixed amplitude at an endpoint would force infinite variation. Hence the principal value exists a.e.; the maximal bound gives its \(L^p\) norm.\qed

\Needspace{12\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/dimension-free-variation-and-jumps-for-rough-singular-integrals}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the random-plane representation and the transfer of the jump estimate through the frame average. The authors take full responsibility for the content of this paper.

\end{document}